\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\title{Gaussian Integers, Sums of Two Squares, and Lagrange's Four-Square Theorem: A Self-Contained Lean~4 Formalization}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{FourSquares.lean}, namespace \texttt{FourSquares}, 2{,}616 lines, 118{,}501 bytes) establishing the classical theory of sums of two and four squares from elementary arithmetic alone. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) primes, Bezout's identity, Euclid's lemma for integers and natural numbers, modular inverses, and a self-contained factorial definition; (ii) Fermat's little theorem, Wilson's theorem, and the exact quadratic-residue dichotomy for $-1$ modulo odd primes ($p \mid x^2 + 1$ solvable for $p \equiv 1 \pmod{4}$ and unsolvable for $p \equiv 3 \pmod{4}$); (iii) the ring of Gaussian integers $\mathbb{Z}[i]$ as a commutative ring without zero divisors, complete classification of its unit group $\{1, -1, i, -i\}$, rounding-division Euclidean algorithm with half-norm remainder bound $2N(a \bmod b) \le N(b)$, and Bezout greatest common divisors in $\mathbb{Z}[i]$; (iv) the Brahmagupta--Fibonacci identity (addition and subtraction forms), multiplicative closure of sums of two squares, and Euclid's parametrization of Pythagorean triples; (v) Fermat's two-square theorem, the prime characterization ($p = a^2 + b^2 \iff p = 2$ or $p \equiv 1 \pmod{4}$), uniqueness of prime representations up to order, and the complete Fermat--Euler characterization of positive integers representable as a sum of two squares via even $p$-adic valuations at primes $p \equiv 3 \pmod{4}$; and (vi) integer quaternions, Euler's four-square identity via quaternion norm multiplicativity, the pigeonhole congruence $p \mid x^2 + y^2 + 1$ for odd primes, parity reduction and Euler's infinite descent for odd multiples $mp$, Lagrange's four-square theorem for all natural numbers, and concrete verified examples. All 29 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}


\section{Introduction}

The representation of integers as sums of two and four squares is one of the founding threads of modern number theory, linking elementary modular arithmetic, Euclidean domains, and noncommutative quaternion algebras \cite{hardy2008,ireland1990,conway2003}. Classic milestones along this thread include:
\begin{itemize}
\item the characterization of primes representable as $a^2 + b^2$ (Fermat's two-square theorem, proved cleanly via the Euclidean ring $\mathbb{Z}[i]$) and its extension to arbitrary positive integers via $p$-adic valuations at primes $p \equiv 3 \pmod{4}$;
\item the composition identities of Brahmagupta--Fibonacci (two squares) and Euler (four squares), interpreted respectively as norm multiplicativity on Gaussian integers $\mathbb{Z}[i]$ and integer quaternions $\mathbb{H}(\mathbb{Z})$;
\item Lagrange's four-square theorem, asserting that every $n \in \mathbb{N}$ is a sum of four integer squares, proved via pigeonhole counting modulo $p$, parity reduction, and Euler's infinite descent.
\end{itemize}

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{FourSquares.lean}, namespace \texttt{FourSquares}). Every definition, helper lemma, and main theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of all 29 declarations are archived in \texttt{anc/verification.log}.

\section{Elementary Arithmetic, Fermat, and Wilson}

A natural number $p$ is prime (\texttt{IsPrime p}) if $p \ge 2$ and every divisor of $p$ equals $1$ or $p$. Strong induction on $b$ yields Bezout's identity (\texttt{bezout}): for all $a, b \in \mathbb{N}$, there exist $x, y \in \mathbb{Z}$ with $\gcd(a, b) = xa + yb$. Combined with prime-factor existence (\texttt{exists\_prime\_factor}), this gives Euclid's lemma over both $\mathbb{Z}$ (\texttt{prime\_dvd\_mul\_int}) and $\mathbb{N}$ (\texttt{prime\_dvd\_mul}).

To stay completely free of external libraries, the file defines:
\begin{itemize}
\item integer rounding division $\mathrm{roundDiv}(x, n) = \lfloor (2x + n)/(2n) \rfloor$ (\texttt{roundDiv}) with the sharp bound $2|x - n\,\mathrm{roundDiv}(x, n)| \le n$ (\texttt{roundDiv\_spec}), strict for odd $n$ (\texttt{roundDiv\_spec\_strict});
\item a self-contained factorial (\texttt{factorial}), duplicate-free ranges (\texttt{listRange}), list products (\texttt{listProd}), and permutation invariance (\texttt{listProd\_perm}, \allowbreak\texttt{perm\_of\_nodup\_subset\_same\_len});
\item elementary core helpers for integer squares (\texttt{int\_sq}, \texttt{nat\_sq}, \texttt{int\_mul\_self\_nonneg}, \allowbreak\texttt{int\_mul\_self\_eq\_zero}) and injective mapping of duplicate-free lists (\texttt{list\_nodup\_map\_on}).
\end{itemize}

Using Bezout's identity, every $a$ with $p \nmid a$ has a unique modular inverse $b \in \{1, \dots, p-1\}$ modulo prime $p$ (\texttt{exists\_mod\_inv}, \texttt{mod\_inv\_unique}), and the self-inverse elements satisfy $a^2 \equiv 1 \pmod{p} \iff a \in \{1, p-1\}$ (\texttt{self\_inv\_mod\_iff}).

\begin{theorem}[Fermat's Little Theorem and Wilson's Theorem]
Let $p$ be a prime.
\begin{enumerate}
\item If $p \nmid a$, then $a^{p-1} \equiv 1 \pmod{p}$ (\texttt{fermat\_little\_theorem}).
\item $p \mid (p - 1)! + 1$ (\texttt{wilson\_theorem}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), multiplication by $a$ modulo $p$ maps the duplicate-free list $L = [1, \dots, p-1]$ injectively into itself, hence permutes $L$. Comparing list products yields $a^{p-1} \prod L \equiv \prod L \pmod{p}$, and Euclid's lemma cancels $\prod L$. For~(2), the case $p = 2$ is immediate; for $p \ge 3$, strong induction on list length pairs every element of $[2, \dots, p-2]$ with its distinct inverse modulo $p$ (\texttt{listProd\_inv\_closed}), giving $(p - 1)! \equiv 1 \cdot (p - 1) \equiv -1 \pmod{p}$.
\end{proof}

\begin{theorem}[Quadratic Character of $-1$]
Let $p$ be an odd prime.
\begin{enumerate}
\item If $p \equiv 1 \pmod{4}$, then there exists $x \in \mathbb{N}$ with $p \mid x^2 + 1$\\(\texttt{exists\_sq\_add\_one\_dvd\_of\_prime\_mod\_four\_eq\_one}).
\item If $p \equiv 3 \pmod{4}$, then for all $y \in \mathbb{N}$, $p \nmid y^2 + 1$\\(\texttt{not\_dvd\_sq\_add\_one\_of\_prime\_mod\_four\_eq\_three}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), let $m = (p - 1)/2$, which is even. Splitting $[1, \dots, p-1]$ into $[1, \dots, m]$ and $[p - m, \dots, p - 1]$ and rewriting $p - j \equiv -j \pmod{p}$ gives $(p - 1)! \equiv (-1)^m (m!)^2 = (m!)^2 \pmod{p}$; Wilson's theorem yields $p \mid (m!)^2 + 1$. For~(2), if $p \mid y^2 + 1$ then $p \nmid y$ and $y^2 \equiv -1 \pmod{p}$; raising to the odd power $(p - 1)/2 = 2k + 1$ gives $y^{p-1} \equiv -1 \pmod{p}$, contradicting Fermat's little theorem.
\end{proof}

\section{The Ring of Gaussian Integers $\mathbb{Z}[i]$}

Gaussian integers are modeled as the structure \texttt{GaussInt} with integer fields \texttt{re} and \texttt{im}, equipped with \texttt{Zero}, \texttt{One}, \texttt{Add}, \texttt{Neg}, \texttt{Sub}, \texttt{Mul}, and \texttt{OfNat} instances, conjugation $\overline{z} = \mathrm{re}(z) - i\,\mathrm{im}(z)$, and norm $N(z) = \mathrm{re}(z)^2 + \mathrm{im}(z)^2$ (\texttt{GaussInt.norm}) together with its natural-number cast \texttt{GaussInt.natNorm}.

The formalization proves all commutative ring axioms (\texttt{add\_comm}, \texttt{add\_assoc}, \texttt{mul\_comm}, \texttt{mul\_assoc}, \texttt{left\_distrib}, \texttt{right\_distrib}, additive inverses, identities, and $i^2 = -1$), conjugation homomorphism properties, the identity $z \overline{z} = N(z)$ (\texttt{mul\_conj}), norm multiplicativity $N(zw) = N(z)N(w)$ (\texttt{GaussInt.norm\_mul}), and absence of zero divisors (\texttt{GaussInt.no\_zero\_divisors}). Units satisfy
\[
\mathrm{IsUnit}(u) \iff N(u) = 1 \iff u \in \{1, -1, i, -i\}
\]
(\texttt{isUnit\_iff\_norm\_eq\_one}, \texttt{isUnit\_iff\_mem\_four}).

Euclidean division defines the quotient by rounding the real and imaginary parts of $a \overline{b}$ divided by $N(b)$:
\[
\mathrm{ediv}(a, b) = \bigl\langle \mathrm{roundDiv}((a\overline{b}).\mathrm{re}, N(b)),\; \mathrm{roundDiv}((a\overline{b}).\mathrm{im}, N(b)) \bigr\rangle,
\qquad
\mathrm{emod}(a, b) = a - b\,\mathrm{ediv}(a, b).
\]

\begin{theorem}[{Euclidean Property and Bezout GCD in $\mathbb{Z}[i]$}]
For all $a, b \in \mathbb{Z}[i]$:
\begin{enumerate}
\item If $b \ne 0$, then $2N(\mathrm{emod}(a, b)) \le N(b)$ (\texttt{GaussInt.norm\_emod\_le\_half}), and in particular $N(\mathrm{emod}(a, b)) < N(b)$ (\texttt{GaussInt.natNorm\_emod\_lt}).
\item There exist $g, x, y \in \mathbb{Z}[i]$ such that $g \mid a$, $g \mid b$, and $g = ax + by$ (\texttt{GaussInt.exists\_gcd}).
\end{enumerate}
\end{theorem}
\begin{proof}
Writing $r = \mathrm{emod}(a, b)$ and $c = a\overline{b}$, we have $r\overline{b} = c - N(b)\,\mathrm{ediv}(a, b)$. Applying \texttt{roundDiv\_spec} to both coordinates gives $4(r\overline{b}).\mathrm{re}^2 \le N(b)^2$ and $4(r\overline{b}).\mathrm{im}^2 \le N(b)^2$. Summing yields $4N(r)N(b) \le 2N(b)^2$, so $2N(r) \le N(b)$ since $N(b) > 0$. Strong induction on $N(b)$ then executes the Euclidean algorithm and back-substitutes the Bezout coefficients.
\end{proof}

\section{Sums of Two Squares and Fermat's Two-Square Theorem}

From \texttt{GaussInt.norm\_mul} we directly deduce both forms of the Brahmagupta--Fibonacci identity (\texttt{brahmagupta\_fibonacci}, \texttt{brahmagupta\_fibonacci\_sub}):
\[
(a^2 + b^2)(c^2 + d^2) = (ac \mp bd)^2 + (ad \pm bc)^2,
\]
multiplicative closure of \texttt{SumTwoSq} (\texttt{sumTwoSq\_mul}), the obstruction $n \equiv 3 \pmod{4} \implies \neg\mathrm{SumTwoSq}(n)$ (\texttt{not\_sumTwoSq\_of\_mod\_four\_eq\_three}), and Euclid's parametrization of Pythagorean triples (\texttt{pythagorean\_triple\_param}):
\[
(m^2 - n^2)^2 + (2mn)^2 = (m^2 + n^2)^2.
\]

\begin{theorem}[Fermat's Two-Square Theorem and Uniqueness]
Let $p$ be a prime.
\begin{enumerate}
\item If $p \equiv 1 \pmod{4}$, then $p = a^2 + b^2$ for some $a, b \in \mathbb{N}$ (\texttt{fermat\_two\_square}).
\item $\mathrm{SumTwoSq}(p) \iff p = 2 \lor p \equiv 1 \pmod{4}$ (\texttt{prime\_sumTwoSq\_iff}).
\item If $p = a^2 + b^2 = c^2 + d^2$ with $a, b, c, d \in \mathbb{N}$, then $(a = c \land b = d)$ or $(a = d \land b = c)$ (\texttt{prime\_sumTwoSq\_unique}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), obtain $x$ with $p \mid x^2 + 1$ and compute a Gaussian GCD $g = \gcd(p, x + i)$ via \texttt{GaussInt.exists\_gcd}. Then $N(g) \mid N(p) = p^2$, leaving $N(g) \in \{1, p, p^2\}$. If $N(g) = 1$, then $g$ is a unit and Bezout's relation implies $p \mid (x - i)$ in $\mathbb{Z}[i]$, contradicting $p \nmid -1$ on the imaginary part. If $N(g) = p^2$, then $p$ divides $g$ and hence divides $x + i$, contradicting $p \nmid 1$. Thus $N(g) = p$, giving $p = \mathrm{re}(g)^2 + \mathrm{im}(g)^2$. Part~(2) combines~(1) with $2 = 1^2 + 1^2$ and the mod-$4$ obstruction. For~(3), the identity $(ad - bc)(ad + bc) = p(d^2 - b^2)$ and Euclid's lemma imply $p \mid ad - bc$ or $p \mid ad + bc$; comparing against the Brahmagupta--Fibonacci identity for $p^2$ forces one square to vanish (excluding degenerate zero-coordinate prime-square cases via primality), yielding $(a, b) = (c, d)$ or $(a, b) = (d, c)$.
\end{proof}

To characterize all positive integers, the formalization defines a well-founded $p$-adic valuation \texttt{padicVal p n} (returning $0$ for $p < 2$ or $n = 0$), proving \texttt{padicVal\_eq\_zero\_of\_not\_dvd}, \texttt{padicVal\_mul\_self}, and \texttt{padicVal\_mul\_coprime}, together with the descent lemma: for prime $p \equiv 3 \pmod{4}$, $p \mid a^2 + b^2 \implies p \mid a \land p \mid b$ (\texttt{prime\_dvd\_sumTwoSq\_of\_mod\_four\_eq\_three}).

\begin{theorem}[Fermat--Euler Characterization]
For every nonzero $n \in \mathbb{N}$,
\[
\mathrm{SumTwoSq}(n) \iff \forall p \text{ prime},\; p \equiv 3 \pmod{4} \implies \mathrm{padicVal}(p, n) \equiv 0 \pmod{2}
\]
(\texttt{sumTwoSq\_iff\_even\_padicVal}).
\end{theorem}
\begin{proof}
For necessity, strong induction on $n$ strips off a factor of $p^2$ whenever $p \mid n$ (using \texttt{prime\_dvd\_sumTwoSq\_of\_mod\_four\_eq\_three}), reducing \texttt{padicVal p n} by $2$. For sufficiency, strong induction extracts a prime factor $q$ of $n$; if $q \equiv 3 \pmod{4}$, evenness forces $q^2 \mid n$ and we peel off the square $q^2$; otherwise $q = 2$ or $q \equiv 1 \pmod{4}$, so $\mathrm{SumTwoSq}(q)$ by \texttt{prime\_sumTwoSq\_iff} and we peel off $q$ via \texttt{sumTwoSq\_mul}.
\end{proof}

\section{Euler's Four-Square Identity and Lagrange's Theorem}

Integer quaternions are defined as \texttt{QuatInt} with integer coordinates $(w, x, y, z)$, Hamilton product \texttt{QuatInt.mul}, and norm $N(q) = w^2 + x^2 + y^2 + z^2$ (\texttt{QuatInt.norm}). Expanding the four squared terms with \texttt{sq\_expand\_4} and canonicalizing every product $(a_i b_j)(a_k b_\ell)$ to $(a_i a_k)(b_j b_\ell)$ via \texttt{mul\_rearrange\_4} reduces norm multiplicativity to linear cancellation discharged directly by \texttt{omega}.

\begin{theorem}[Euler's Four-Square Identity]
For all integer quaternions $p, q$, $N(pq) = N(p)N(q)$ (\texttt{QuatInt.norm\_mul}). Explicitly, for all $a_1, \dots, a_4, b_1, \dots, b_4 \in \mathbb{Z}$,
\begin{equation*}
\begin{aligned}
&(a_1^2 + a_2^2 + a_3^2 + a_4^2)(b_1^2 + b_2^2 + b_3^2 + b_4^2) \\
&\quad = (a_1 b_1 - a_2 b_2 - a_3 b_3 - a_4 b_4)^2 + (a_1 b_2 + a_2 b_1 + a_3 b_4 - a_4 b_3)^2 \\
&\qquad + (a_1 b_3 - a_2 b_4 + a_3 b_1 + a_4 b_2)^2 + (a_1 b_4 + a_2 b_3 - a_3 b_2 + a_4 b_1)^2
\end{aligned}
\end{equation*}
(\texttt{euler\_four\_square}). Consequently, sums of four squares are closed under multiplication (\texttt{sumFourSq\_mul}).
\end{theorem}

To prove Lagrange's theorem, we first establish the pigeonhole congruence for every odd prime $p$.

\begin{lemma}[Pigeonhole Congruence]
For every odd prime $p$, there exist $x, y \in \mathbb{N}$ with $x \le \lfloor p/2 \rfloor$, $y \le \lfloor p/2 \rfloor$, and $p \mid x^2 + y^2 + 1$ (\texttt{exists\_sq\_add\_sq\_add\_one\_dvd}).
\end{lemma}
\begin{proof}
The maps $x \mapsto x^2 \bmod p$ and $y \mapsto (p - 1 - (y^2 \bmod p)) \bmod p$ are each injective on $S = \{0, 1, \dots, \lfloor p/2 \rfloor\}$. Their images are duplicate-free lists in $\{0, \dots, p-1\}$ whose combined length $2(\lfloor p/2 \rfloor + 1) = p + 1$ exceeds $p$. By the list pigeonhole lemma (\texttt{exists\_overlap\_of\_nodup\_length\_gt}), the images overlap, yielding $x, y \in S$ with $x^2 + y^2 + 1 \equiv 0 \pmod{p}$.
\end{proof}

\begin{theorem}[Lagrange's Four-Square Theorem]
Every prime $p$ (\texttt{lagrange\_prime}) and every natural number $n$ (\texttt{lagrange\_four\_square}) is a sum of four squares.
\end{theorem}
\begin{proof}
For $p = 2$, write $2 = 1^2 + 1^2 + 0^2 + 0^2$. For an odd prime $p$, the pigeonhole lemma supplies $m$ with $1 \le m < p$ and $mp = x_1^2 + x_2^2 + x_3^2 + x_4^2$ (\texttt{IsMulFourSq m p}). Strong induction descends on $m$:
\begin{itemize}
\item If $m = 1$, taking absolute values finishes the proof.
\item If $m$ is even, then $x_1 + x_2 + x_3 + x_4$ is even, so the four variables partition into two same-parity pairs $(u_1, u_2)$ and $(u_3, u_4)$; the identity $(u + v)^2 + (u - v)^2 = 2(u^2 + v^2)$ yields $(m/2)p$ as a sum of four integer squares (\texttt{isMulFourSq\_half\_of\_even}).
\item If $m \ge 3$ is odd, take centered residues $y_j = x_j - m\,\mathrm{roundDiv}(x_j, m)$ satisfying $2|y_j| < m$. Then $s = \sum y_j^2 = mk$ with $1 \le k < m$ (positivity follows because $s = 0$ would imply $m \mid x_j$ for all $j$ and hence $m \mid p$). Multiplying the quaternions $(x_1, x_2, x_3, x_4)$ and $(y_1, -y_2, -y_3, -y_4)$ yields a quaternion of norm $m^2 kp$ whose four coordinates are each divisible by $m$ modulo $m$; dividing by $m$ gives $\mathrm{IsMulFourSq}(k, p)$ (\texttt{isMulFourSq\_descend\_odd}).
\end{itemize}
Finally, strong induction on $n$ handles $n = 0, 1$ directly and factors any $n \ge 2$ as $pk$ with $p$ prime, applying \texttt{sumFourSq\_mul} to \texttt{lagrange\_prime} and the inductive hypothesis.
\end{proof}

Section~8 of \texttt{FourSquares.lean} also includes concrete machine-checked witnesses: \texttt{example\_5\_sumTwoSq}, \texttt{example\_13\_sumTwoSq}, \texttt{example\_17\_sumTwoSq}, \texttt{example\_29\_sumTwoSq}, \texttt{example\_not\_sumTwoSq\_3}, \texttt{example\_not\_sumTwoSq\_21} (via \texttt{sumTwoSq\_iff\_even\_padicVal}), \texttt{example\_lagrange\_7}, and \texttt{example\_lagrange\_15}.

\section{Lean 4 Verification and Provenance}

The file \texttt{FourSquares.lean} (2{,}616 lines, 118{,}501 bytes) compiles under Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 29 declarations audited by \texttt{\#print axioms}, matching \texttt{anc/verification.log} verbatim.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}ll@{}}
\toprule
Lean Declaration (\texttt{FourSquares.*}) & Verified Axioms \\
\midrule
\texttt{bezout} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{prime\_dvd\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fermat\_little\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{wilson\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{exists\_sq\_add\_one\_dvd\_of\_prime\_mod\_four\_eq\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{not\_dvd\_sq\_add\_one\_of\_prime\_mod\_four\_eq\_three} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussInt.mul\_assoc} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussInt.norm\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussInt.no\_zero\_divisors} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussInt.isUnit\_iff\_mem\_four} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussInt.norm\_emod\_le\_half} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussInt.natNorm\_emod\_lt} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussInt.exists\_gcd} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{brahmagupta\_fibonacci} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{brahmagupta\_fibonacci\_sub} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{sumTwoSq\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{not\_sumTwoSq\_of\_mod\_four\_eq\_three} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{pythagorean\_triple\_param} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fermat\_two\_square} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{prime\_sumTwoSq\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{prime\_sumTwoSq\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{prime\_dvd\_sumTwoSq\_of\_mod\_four\_eq\_three} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{sumTwoSq\_iff\_even\_padicVal} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{QuatInt.norm\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{euler\_four\_square} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{sumFourSq\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{exists\_sq\_add\_sq\_add\_one\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lagrange\_prime} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{lagrange\_four\_square} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 29 declarations checked in \texttt{FourSquares.lean} (namespace \texttt{FourSquares}; verbatim transcript in \texttt{anc/verification.log}). Zero \texttt{sorryAx}, zero \texttt{Lean.ofReduceBool}, zero custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization (\texttt{FourSquares.lean}) and this LaTeX manuscript (\texttt{main.tex}) were generated with AI assistance (Google Gemini / Antigravity) under contributor Jaden Wong, with no human authorship claimed. Every theorem statement and proof was independently machine-checked by the Lean~4.37.1 kernel; the full verification log appears in \texttt{anc/verification.log}.

\end{document}